\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=27mm,bottom=28mm,footskip=14mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[authoryear,round]{natbib}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Directional quantiles of symmetric convex measures},
  pdfauthor={Youcheng Wang},pdfsubject={Halfspace depth and floating bodies},
  pdfkeywords={Convex measures, directional quantiles, floating bodies, halfspace depth, support functions}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\numberwithin{equation}{section}

\begin{document}

\begin{center}
{\LARGE\bfseries Directional quantiles of\\[4pt]symmetric convex measures\par}
\medskip
{\large Youcheng Wang\par}
\end{center}
\begin{abstract}
A halfspace depth region is an intersection of directional quantile
halfspaces. We prove that each defining hyperplane touches the region
at every positive level below the median for any full-dimensional,
centrally symmetric convex probability measure in the sense of Borell.
Equivalently, the upper directional quantile of the centered law is a
norm. This includes the range $-\infty\le s<-1$ of $s$-concave
measures. Matching first moments on opposite rays of a planar section
decomposes a quantile second derivative into a square and a convexity
remainder. Approximation removes all moment and smoothness assumptions.
The remainder yields Lipschitz unit normals if the region contains all
density maximizers in its interior. With a unique maximum, a globally
continuously differentiable density and a finite second moment, the
boundaries are twice continuously differentiable with positive principal
curvatures. In dimensions two and higher, even a positive analytic density with
finite moments of every order below two can have a region whose
boundary fails to be twice differentiable. The density power $-1/d$ is sharp for the support
identity. Even with elliptical density superlevel sets, the identity
can fail throughout an interval of levels next to the median.
\end{abstract}


\section{Quantiles and floating bodies}\label{sec:start}

Let $X$ have a centrally symmetric law $P$ of full affine dimension in
$\R^d$, $d\ge2$. We take the center as origin. For now suppose that
$P$ has a density positive throughout the interior $\Omega$ of its
convex support. For $0<\alpha\le1/2$ let $H_\alpha(0)=0$ and define
$H_\alpha(u)$ for $u\ne0$ by
\begin{equation}\label{eq:quantile}
 P\{\ip{u}{X}\ge H_\alpha(u)\}=\alpha .
\end{equation}
Each nonzero projection has a continuous distribution function, strictly
increasing inside its range. Thus the quantile is unique and jointly
continuous in level and unit direction, by strict crossing and weak
convergence of projections. It is even and positively homogeneous in
$u$, and positive off zero if $\alpha<1/2$.

The halfspace depth $D_P$ and the corresponding Tukey region are
\begin{equation}\label{eq:depth}
 \begin{aligned}
 D_P(x)&=\inf_{\norm u=1}P\{\ip{u}{X}\ge\ip{u}{x}\},\\
 K_\alpha&=\{x:D_P(x)\ge\alpha\}
       =\bigcap_{\norm u=1}\{x:\ip{u}{x}\le H_\alpha(u)\}.
 \end{aligned}
\end{equation}
The last equality follows by monotonicity. For the general quantile
envelope formulation see \citet[Theorem~2]{KM}. At each
$0<\alpha<1/2$, continuity
and positivity on the sphere ensure that $K_\alpha$ is a convex body.
How much of the projection information can we recover from this body?
Writing $h_C(u)=\sup_{x\in C}\ip{u}{x}$ for the support function,
we always have $h_{K_\alpha}\le H_\alpha$. Recovering all quantiles
would require equality in every direction. An individual inequality
in \eqref{eq:depth} could be slack at every point of the intersection.

\subsection{Main result}

A \emph{convex measure} satisfies
\begin{equation}\label{eq:borell}
 P((1-\lambda)A+\lambda B)\ge\min\{P(A),P(B)\}
\end{equation}
for compact sets of positive mass and $0<\lambda<1$. This is
$(-\infty)$-concavity of the measure. Every $s$-concave law in Borell's
hierarchy satisfies it. For finite $s\ne0$ the stronger right side
is $((1-\lambda)P(A)^s+\lambda P(B)^s)^{1/s}$, with the weighted
geometric mean at $s=0$. Compact sets suffice by inner regularity, with
inner measure on the left for general Borel sets.

\begin{theorem}\label{thm:norm}
For every full-dimensional symmetric convex probability measure on $\R^d$
and every $0<\alpha<1/2$, $H_\alpha$ is a norm. Equivalently,
$h_{K_\alpha}=H_\alpha$. Every supporting hyperplane of $K_\alpha$
cuts off exterior mass $\alpha$.
\end{theorem}

For the equivalence between active constraints and sublinearity see
\citet[Proposition~1 in the preprint]{Br}. Here is the short argument.
Suppose $H_\alpha$ is sublinear.
By Hahn--Banach, for each $u$ there is a linear functional dominated
by $H_\alpha$ and attaining $H_\alpha(u)$ at $u$. Its representing
vector belongs to $K_\alpha$ by \eqref{eq:depth}. Conversely, support
functions are sublinear. Under the present assumptions the support
identity is equivalent to the \emph{Dupin property}, meaning that each
outer supporting halfspace of the central region has mass $\alpha$
\citep[Section~3.4]{N}. It is also equivalent to existence of a
nonempty compact convex set with this property. Such a set has a
support face in every direction, and uniqueness in \eqref{eq:quantile}
forces its support function to be $H_\alpha$. It must then be $K_\alpha$.

We use this convention for the floating body questions of
\citet[Section~6]{NSW}. We use the problem and proposition numbers
in their preprint. The convention agrees with the convex body notation
on p.~33 and the identification in Proposition~28 there.
The term \emph{nonempty convex set} in the public page proofs (p.~40)
requires care. Allowing arbitrary unbounded sets would admit even a
single quantile halfspace, with only one supporting hyperplane.
The ordinary convex floating body, the intersection in
\eqref{eq:depth}, exists here even if the Dupin property fails.
At $\alpha=1/2$ we have $H_{1/2}=0$, $K_{1/2}=\{0\}$ and all
hyperplanes through zero bisect the mass. This is a degenerate
median region. In dimension one the corresponding support assertion
follows directly by taking the two endpoints of the central interval.

\subsection{The range of concavity}

By \citet[Definition~1.1 and Theorem~1.1]{Bo}, a nondegenerate law
satisfying \eqref{eq:borell} is an affine image of a law in dimension
$1\le k\le d$ with convex inverse $k$th root of its density. Full affine
dimension forces $k=d$ and invertibility. Thus the support is convex
and we may write $f=V^{-d}$ in $\Omega$ with $V$ finite and convex.
A zero of $V$ there would contradict integrability by local Lipschitz
continuity. Symmetry and interior continuity give $0\in\Omega$ and
$V\ge V(0)>0$. We close the epigraph of $V$ restricted to $\Omega$
and use $\infty^{-d}=0$. This fixes an even upper semicontinuous
representative of $f$, changing no probability. Sections through the
interior will be treated separately.

For finite $s<0$ the density power is $p_s=s/(1-ds)=-1/(d-1/s)$.
Thus $s=-1$ gives $-1/(d+1)$, and $s=-\infty$ gives $-1/d$.
We read Problem~7 of \citet{NSW} according to the set-mass definition
\eqref{eq:borell}. In the density display that follows their definition
(preprint p.~14, page proofs p.~18), the minimum at $s=-\infty$
expresses only quasi-concavity. This weaker condition belongs to the
setting of Problem~8. For example, $f(x)\propto\exp(-\sqrt{\norm x})$
has ball superlevel sets, yet $f^{-1/d}$ is strictly concave on rays
at radii between $0$ and $d^2$.

For $s\ge-1$ the support conclusion follows from the strip argument
of \citet[Theorem~6.1]{B}. The support identity is explicit in
\citet[Theorem~4.3 in the preprint]{MT}. In fact, setting
$W(u)=P\{|\ip{u}{X}|\le1\}$, we have for $0<\alpha<1/2$
\begin{equation}\label{eq:strip}
 G_\alpha=\{W\ge1-2\alpha\}=\{H_\alpha\le1\},\qquad
 K_\alpha=G_\alpha^\circ .
\end{equation}
Convexity of $1/W$ in Bobkov's Lemma~6.2 suffices, but only convexity
of $G_\alpha$ is needed (his remark on p.~327). Its gauge is $H_\alpha$.
The tangency argument on p.~327 gives support values. In the printed
notation on pp.~322 and 326, reading his (6.1) literally would put
$H_\alpha(\theta)\theta$ on the boundary for every unit $\theta$.
This radial interpretation fails. For $N(0,\Sigma)$ with $\Sigma=\operatorname{diag}(4,1)$,
$K_\alpha$ is the ellipsoid $x^\top\Sigma^{-1}x\le q^2$ with $q$ the
standard normal upper $\alpha$-quantile. At $\theta=(1,1)/\sqrt2$,
$H_\alpha(\theta)\theta$ has squared ellipsoid gauge
$(\theta^\top\Sigma\theta)(\theta^\top\Sigma^{-1}\theta)=25/16$.

The distinction between the two convexity conditions in the strip
argument matters. For $0<\gamma<1$ the law with
$f(x)=c(1+\norm x)^{-d-\gamma}$ is $s$-concave for $s=-1/\gamma<-1$.
As $t\downarrow0$, substitution gives
\begin{equation}\label{eq:secant}
 t^{-\gamma}(1-W(te_1))
 =c\int_{|z_1|>1}(t+\norm z)^{-d-\gamma}\dd z
 \longrightarrow c\int_{|z_1|>1}\norm z^{-d-\gamma}\dd z\in(0,\infty).
\end{equation}
The right secant slopes of $1/W$ at zero tend to infinity, which is
impossible for a finite convex function.

\subsection{What the support identity gives}

Theorem~\ref{thm:norm} extends the support result to $s<-1$ and the
endpoint $s=-\infty$, answering Problem~7 with the median convention
above. Sections~\ref{sec:plane} and \ref{sec:pass} prove it by a
planar decomposition valid at every level, followed by approximation.
Keeping a positive part of the decomposition yields a common
interior ball radius and uniqueness of minimizing halfspaces at the
levels covered by Theorem~\ref{thm:rolling}. Theorem~\ref{thm:c2}
gives a condition for positive curvature in terms of the original
density. These give sufficient conditions for Problem~9.
Examples~\ref{ex:jump} and \ref{ex:critical} show that a corner in
the log-density or a critical tail can prevent the boundary from
being twice differentiable.

Theorem~\ref{thm:sharp} shows that the density power cannot be weakened
even for positive analytic densities. Proposition~\ref{prop:ellipses}
exhibits failure even when the positive superlevel sets below the maximum
are ellipses. Thus the assumptions in Problem~8 do not ensure the Dupin
property at \emph{every} level.

\section{A section identity in the plane}\label{sec:plane}

\subsection{Differentiating a directional quantile}
Use planar coordinates $(x,y)$. Suppose $f$ is positive
and $C^1$ on $\R^2$, with
\begin{equation}\label{eq:decay}
 |f(z)|+\norm{\nabla f(z)}\le C(1+\norm z)^{-4}.
\end{equation}
Normalization is unnecessary in the section calculation. Define
\begin{equation}
 A(h)=\int f(h,y)\dd y,\quad m(h)=\frac{\int y f(h,y)\dd y}{A(h)},\quad
 J(h)=\int (y-m(h))^2 f(h,y)\dd y.
\end{equation}
Here $J$ includes the density factor $A$. For a probability density let
$H(t)=H_\alpha(1,t)$ and put $h=H(0)$. Introduce
\begin{equation}
 D(t,b)=\int_\R\int_{b-ty}^\infty f(x,y)\dd x\dd y .
\end{equation}
At $(0,h)$ the first and second partial derivatives are
\begin{equation}
 \begin{gathered}
 D_b=-A,\qquad D_t=Am,\\
 D_{bb}=-\int f_x,\qquad D_{bt}=\int y f_x,\qquad
 D_{tt}=-\int y^2 f_x .
 \end{gathered}
\end{equation}
All integrals here are in $y$ at $x=h$. For nearby $(t,b)$ the
differentiated integrands have the integrable majorant
$C(1+y^2)(1+|y|)^{-4}$. Since $D_b<0$, implicit differentiation of
$D(t,H(t))=\alpha$ gives $AH''=D_{tt}+2H'D_{bt}+(H')^2D_{bb}$ at zero and
\begin{equation}\label{eq:formula}
 H'(0)=m(h),\qquad
 A(h)H''(0)=-\int (y-m(h))^2 f_x(h,y)\dd y=-J'(h).
\end{equation}
Centering cancels the $m'$ term. Differentiating the normalized variance
$J/A$ alone would omit the variation of $A$.
The decay assumption persists under invertible linear maps.

Formula \eqref{eq:formula} has direct precedents in the sensitivity
analysis of value at risk. In \citet[Property~1]{GLS}, take returns
$-(X_1,X_2)$ and positions $(1,t)$. Evaluate the second component of
the gradient and the $(2,2)$ entry of the Hessian at $t=0$. Their projected return
density satisfies $g(-h)=A(h)$, so $(\log g)'(-h)=-A'(h)/A(h)$.
Writing $S(h)=\operatorname{Var}(X_2\mid X_1=h)$, the second derivative
is $-(A'/A)S-S'=-(AS)'/A$. In \citet[Theorem~1.1, (1.4)--(1.5)]{GH},
use the payoff $X_1+tX_2$ and lower quantile order $1-\alpha$.
The payoff has zero second derivative, leaving the same product
derivative. The first reference assumes second moments and the second
uses smoothness, moment and regular-value hypotheses. Our direct
differentiation uses only the displayed domination. For instance,
$f(z)\propto(1+\norm z^2)^{-2}$ satisfies \eqref{eq:decay} in the plane
and has infinite second moment.

\subsection{A sign decomposition at each height}

The product derivative has no apparent sign. We match the two halves
of a centered section using the amount of \emph{first moment} on each
ray. This gives the square and the nonnegative remainder in
\eqref{eq:square}.
\begin{lemma}\label{lem:transport}
Assume in addition that $f$ is even under joint reflection, and
$V=f^{-1/2}$ is convex. Then $J'(h)\le0$ for every $h>0$.
If $V$ is strictly convex, the inequality is strict.
\end{lemma}

\begin{proof}
Fix $h>0$ and put $\ell=m(h)/h$.
Use the single determinant-one shear $(x,y)\mapsto (x,y-\ell x)$.
At every abscissa $a$ the new density is $f(a,y+\ell a)$, its section
mass is unchanged and its mean is $m(a)-\ell a$. Hence the entire
function $J$ is unchanged, including its derivative at $h$.
The new mean vanishes at $h$, and the shear commutes with joint reflection.
Write $f,V$ for the transformed functions. For
$\epsilon\in\{-1,1\}$ and $r>0$, set
\begin{equation}
 F_\epsilon(r)=V(h,\epsilon r),\quad f_\epsilon(r)=F_\epsilon(r)^{-2},
 \qquad \dd\nu_\epsilon(r)=r f_\epsilon(r)\dd r .
\end{equation}
The two measures have the same finite positive mass. Let $T_\epsilon$
be the increasing transport from $\nu_\epsilon$ to $\nu_{-\epsilon}$,
obtained by equating their integrals from zero. It is $C^1$ on
$(0,\infty)$, the two maps are inverse, and, abbreviating $T=T_\epsilon$,
$F=F_\epsilon$, $G=F_{-\epsilon}$, we have
\begin{equation}\label{eq:pair}
 r F(r)^{-2}=T G(T)^{-2}T',\quad
 q=\frac{T}{r},\quad \lambda=\frac{G(T)}{F(r)},\quad qT'=\lambda^2.
\end{equation}

Use convexity at $(h,\epsilon r)$ with comparison point $(-h,\epsilon T)$.
By joint reflection the potential there is $G(T)$. The supporting-plane
remainder is
\begin{equation}\label{eq:resid}
 B_\epsilon(r)=G(T)-F(r)+2hV_x(h,\epsilon r)-(T-r)F'(r)\ge0.
\end{equation}
This quantity is positive for a strictly convex potential.
Work first on $[a,b]\subset(0,\infty)$, retaining the endpoint terms. Abbreviate $f_\epsilon$ by $w$ and $B_\epsilon$ by $B$.
Solving \eqref{eq:resid} for $2h V_x$ and using $w'=-2w F'/F$ gives
\begin{equation}
 -2hr^2 f_x(h,\epsilon r)=
 2r^2 w(1-\lambda+B/F)-r^2(T-r)w'.
\end{equation}
Integrating the last term by parts adds
$[2(q-1)+T'-1]r^2w$ to the integrand. By \eqref{eq:pair},
\begin{equation}
 2(1-\lambda)+2(q-1)+T'-1
  =2q+T'-1-2\sqrt{qT'}
  =(\sqrt q-\sqrt{T'})^2+q-1 .
\end{equation}
Thus the finite-interval identity is
\begin{align}
 -2h\int_a^b r^2 f_x(h,\epsilon r)\dd r
 &=-\big[r^2(T-r)w\big]_a^b+\int_a^b(T-r)\dd\nu_\epsilon \notag\\
 &\quad+\int_a^b r^2 w\left[(\sqrt q-\sqrt{T'})^2+
                  \frac{2B}{F}\right]\dd r. \label{eq:finite}
\end{align}

At zero the boundary term vanishes since $T(0+)=0$.
At infinity put $M_\epsilon=\int r\dd\nu_\epsilon<\infty$.
Transport gives
\begin{equation}
 \int_1^\infty r^2(T+r)w\,\frac{\dd r}{r}
 \le M_\epsilon+M_{-\epsilon}<\infty .
\end{equation}
Since $\dd r/r$ has infinite mass there, an increasing sequence of
upper endpoints makes the boundary term tend to zero. The sequence
may depend on the sign. The left side converges absolutely by
\eqref{eq:decay}. The signed integral converges absolutely to
$M_{-\epsilon}-M_\epsilon$, and the last integral increases to its
full value. This also proves finiteness of that value without a
bound on $T'$. In fact \eqref{eq:finite} now forces the boundary term to vanish along all upper endpoints, since each integral has a limit. Only now add the two identities. The signed integrals
cancel, leaving
\begin{equation}\label{eq:square}
 -2hJ'(h)=\sum_{\epsilon=\pm1}\int_0^\infty
 \frac{r^2}{F_\epsilon^2}
 \left[\left(\sqrt{T_\epsilon/r}-\sqrt{T_\epsilon'}\right)^2+
 \frac{2B_\epsilon}{F_\epsilon}\right]\dd r .
\end{equation}
This proves both assertions.
\end{proof}

A section mean balances first moments, whereas the two ray masses
can be very different. For instance, take $f\propto V^{-2}$ with
\begin{equation}
 V(x,y)=2+\sqrt{1+y^2}+R^{-2}(x^2+y^2)+(|x+y|-R)_+^2,\qquad R\ge2.
\end{equation}
This strictly convex $C^1$ potential gives \eqref{eq:decay}.
At $x=R$ write $w(y)=V(R,y)^{-2}$. Then $w(y)\le(3+|y|)^{-2}$
and $w\ge1/36$ on $[-1,0]$. The first moment on the positive ray
is at most $\int_0^\infty y(3+y^2)^{-2}\dd y=1/6$. On the negative ray
$V(R,-r)\le6r$ for $1\le r\le R$, giving first moment at least
$(\log R)/36$ in absolute value. The mean $m_R$ tends to $-\infty$,
so the mass fraction below $m_R$ is at most $36/(3+|m_R|)$ for large
$R$. Normalizing the two ray masses separately would change
\eqref{eq:pair}.
\begin{proposition}[Equality in the section inequality]\label{prop:equality}
Under the assumptions of Lemma~\ref{lem:transport}, fix $h>0$.
Then $J'(h)=0$ if and only if,
in the coordinates after the centering shear, $f(x,y)$ is independent of
$x$ on the whole strip $|x|\le h$. In particular a unique maximum of the
planar density at zero suffices for strict inequality at every $h>0$.
\end{proposition}
\begin{proof}
If equality holds, continuity and \eqref{eq:square} give
$T'=T/r$ and $B_\epsilon=0$ throughout $(0,\infty)$. Thus $T=cr$.
The transport identity at the origin, where $F(0)=G(0)>0$, forces
$c=1$. Now $F(r)=G(r)$ and $V_x(h,\epsilon r)=0$. By convexity in $x$,
equal values at $\pm h$ and a horizontal supporting line at $h$ force
constancy between the two endpoints, also at $r=0$ by continuity.
The converse follows from differentiability at the edge of the strip.
\end{proof}

\section{Passage to convex measures}\label{sec:pass}

\begin{proof}[Proof of Theorem~\ref{thm:norm}]
First consider a planar density as in Lemma~\ref{lem:transport}. For independent
linear functionals $u,v$, apply \eqref{eq:formula} to the pair
$(\ip{u}{X},\ip{v}{X})$. Its density has the same properties, including
convexity of its inverse square root. The projected quantile $h$ is
positive by symmetry. Consequently
\begin{equation}
 \left.\frac{\mathrm d^2}{\mathrm dt^2} H_\alpha(u+tv)\right|_{t=0}\ge0.
\end{equation}
The same argument applies along the whole line. On lines through zero
the function is a positive multiple of absolute value, so convexity holds
on all lines.

\emph{Approximation at fixed support radius.}
Use the closed potential of Section~\ref{sec:start}.
We give the estimates in dimension $k\ge2$ for later use, with density
$V^{-k}$. For $R>0$ set $V_R=V$ on the closed ball of radius $R$
and $+\infty$ elsewhere. Its effective domain need not be closed.
It contains a neighborhood of zero and is contained in a compact ball.
For $n=1,2,\ldots$ set
\begin{equation}\label{eq:envelope}
 V_{R,n}(z)=\inf_y\{V_R(y)+n\norm{z-y}^2\}.
\end{equation}
This even convex function is $C^1$. Compactness of the ball and
lower semicontinuity give a minimizer, which is unique by strict
convexity of the cost. Every limit point of minimizers at convergent
arguments minimizes at the limit, by comparison with each fixed
competitor. Thus $y_n(z)$ depends continuously on $z$. Comparing
the two minimizing values at nearby arguments gives
$\nabla V_{R,n}(z)=2n(z-y_n(z))$. In particular
\begin{equation}
 V(0)+n(\norm z-R)_+^2\le V_{R,n}(z)\le V(0)+n\norm z^2,\qquad
 \norm{\nabla V_{R,n}(z)}\le2n(\norm z+R).
\end{equation}
For fixed $R,n$, $V_{R,n}^{-k}$ and its gradient decay at least as
$(1+\norm z)^{-2k}$. In particular \eqref{eq:decay} holds for $k=2$.

For fixed $R$, $V_{R,n}\uparrow V_R$ at every point. Indeed a finite
limit forces $y_n(z)\to z$ and lower semicontinuity gives the missing
lower bound. The inverse powers are dominated by
$V_{R,1}^{-k}\in L^1(\R^k)$. First let $n\to\infty$ by dominated
convergence, then let $R\to\infty$ using $V_R^{-k}\uparrow V^{-k}$.
Both steps give $L^1$ convergence also after normalization.
In each limit the support is convex, with zero in its interior and positive density throughout that interior. No boundary values are needed.
Consequently every nonzero projection strictly crosses its target
quantile. Indeed the two tails at a sufficiently small distance on
either side bracket $\alpha$ strictly, and total variation preserves
this bracketing eventually. In dimension two we may therefore pass
both limits, in order, at each of the three arguments of a
subadditivity inequality. The value at a zero argument is fixed by
definition. We used moments only for the smoothed sections.

\emph{Reduction from dimension $d$.}
Let $L$ be a surjective linear map to the plane. For compact plane sets $A,B$
of positive image mass apply the convex-measure inequality to
$L^{-1}A\cap R\mathbb B$ and $L^{-1}B\cap R\mathbb B$ for large $R$,
where $\mathbb B$ is the Euclidean unit ball. Their weighted sum maps
into $(1-\lambda)A+\lambda B$. Increasing $R$ proves convexity of the
image law. It is symmetric and full-dimensional, since confinement
to a line would force confinement of the original law to a hyperplane.
For linearly independent $u,v$ apply the planar result to
$Lx=(\ip{u}{x},\ip{v}{x})$ and the directions
$e_1,e_2,e_1+e_2$. For dependent $u,v$ subadditivity follows from
absolute homogeneity. This proves Theorem~\ref{thm:norm}.
\end{proof}

It would be restrictive to differentiate the sections of the limiting
law directly. The integrable planar density proportional to
$(1+x^2+|y|)^{-2}$ has a convex inverse square root. Yet every vertical
section has infinite absolute first moment, so even the centering
shear used in Lemma~\ref{lem:transport} need not be available before
approximation.

\subsection{Equal cap masses and nonunique normals}

Uniqueness of the minimizing direction is a separate question
\citep[Section~3.6, Question~2]{N}. For instance, at $(t,0)$ with
$0<t<1$ the uniform law on $[-1,1]^2$ has minimizing normals proportional
to $(1,v)$ for every $|v|\le1-t$. Indeed, at $\alpha=(1-t)/2$ direct
conditioning gives $H_\alpha(1,v)=t$ on that interval.
By homogeneity and Theorem~\ref{thm:norm}, the gradient at $(1,0)$
is the support point $(t,0)$, where all these constraints are active.
The same phenomenon can occur for a smooth density with full support.

\begin{example}[A smooth log-concave law with corners]\label{ex:plateau}
Let $V_0(x,y)=\max(1,|x|,|y|)$ and convolve it with a smooth, nonnegative
radial mollifier of integral one supported in the disk of radius $1/16$.
Write $U$ for the convolution. Then $f\propto e^{-U}$ is positive,
$C^\infty$, log-concave and even in each coordinate, with exponential
tails. For $|x|\le(1+|y|)/4$, the integrand in the convolution is
independent of $x$ since $|x|+1/16<\max(1,|y|-1/16)$ throughout
that range. For $0<t\le1/4$ and $|v|\le1/4$, both $t$ and $t-vy$
are in this interval. Thus
\begin{equation}
 P(X_1+vX_2\ge t)-P(X_1\ge t)=\int v y f(0,y)\dd y=0.
\end{equation}
To see global optimality, put $\alpha=P(X_1\ge t)$. Then
$H_\alpha(1,v)=t$ for all these $v$. By Theorem~\ref{thm:norm} the gradient at
$(1,0)$ is the exposed point $(t,0)$, so these normals all minimize
at that point. This example retains a plateau, as in \citet[Section~5.1 in the author manuscript]{GN},
and has full support. It illustrates the difference between exact
cut-off masses and a unique supporting hyperplane.
\end{example}

\section{Regularity of the regions}\label{sec:reg}

\subsection{A common interior ball radius}

Write $\mathbb B$ for the Euclidean unit ball. Let
$M=\{x:f(x)=f(0)\}$ for the closed extension fixed in
Section~\ref{sec:start}. All positive superlevel sets of $f$ are compact.
Indeed a sublevel set of $V$ strictly above its minimum contains a ball
and has finite volume by integrability. Convexity then makes it bounded.
The assertion for $M$ follows by inclusion.

\begin{theorem}\label{thm:rolling}
Under the assumptions of Theorem~\ref{thm:norm}, fix
$0<a_1\le a_2<1/2$ and suppose $M\subset\operatorname{int} K_{a_2}$.
There is a single $c>0$ such that for every $\alpha\in[a_1,a_2]$
\begin{equation}\label{eq:rolling}
 H_\alpha-c\norm{\cdot}\ \text{is convex},\qquad
 K_\alpha=C_\alpha+c\mathbb B
\end{equation}
for some compact convex set $C_\alpha$. The boundary of $K_\alpha$ is
$C^{1,1}$ and its outward unit normals satisfy
\begin{equation}\label{eq:normal}
 \norm{n(x)-n(y)}\le c^{-1}\norm{x-y},\qquad x,y\in\partial K_\alpha .
\end{equation}
Every point of depth in $[a_1,a_2]$ has a unique minimizing direction.
In particular, if the density has a unique maximum at zero, these
conclusions hold on every compact subinterval of $(0,1/2)$.
\end{theorem}

No moment or differentiability condition is imposed. A maximum on the
support boundary would also give interior maxima on its segment to zero
by convexity of $V$. For a density positive throughout $\R^d$, even a
plateau is allowed at sufficiently small positive depth levels. Indeed,
the cap mass in \eqref{eq:depth} is continuous and bounded away from
zero on the product of $M$ and the unit sphere, so $D_P$ exceeds every
sufficiently small level on a neighborhood of $M$.

\begin{proof}
All the relevant $K_\alpha$ lie in $K_{a_1}\subset\Omega$.
A point outside $\Omega$ has depth zero by separation and hyperplane
nullity. Also $\min_{\norm u=1}H_{a_2}(u)>0$.
Fix $\sigma>0$ with $M+\sigma\mathbb B\subset K_{a_2}$.

\emph{An approximation in the full dimension.}
Take $V=f^{-1/d}$ with its even closed convex extension and use the
preceding truncation and infimum construction in $\R^d$. For every
integer $R\ge1$ choose $n(R)\ge R$ such that
\begin{equation}
 \big\|V_{R,n(R)}^{-d}-V_R^{-d}\big\|_1\le R^{-1}.
\end{equation}
The fixed-$R$ dominated convergence argument applies with tail order
$2d$. Denote the normalized sequence by $f_n$, relabeling its single
index. Then $f_n\to f$ in $L^1$. There is a uniform bound
\begin{equation}\label{eq:potentialbound}
 f_n(z)\le C(1+\norm z)^{-d}.
\end{equation}
Indeed, boundedness of a sublevel set strictly above the minimum
and convexity along rays give $V(z)\ge c_0\norm z-C_0$ for some
$c_0>0$. The infimum with the quadratic cost loses at
most $c_0^2/(4n(R))$ in the linear lower bound. The positive lower bound
$V(0)$ still holds and the normalization constants converge.
For $z_n\to z\in\Omega$ the competitor $y=z_n$ is admissible
eventually. The minimizing cost is bounded, so its optimizer tends to
$z$ as $n(R)\to\infty$. Continuity gives $f_n(z_n)\to f(z)$.
For $z\notin\overline\Omega$ the distance penalty diverges and
$f_n(z_n)\to0$. These statements make no assertion about sequences
converging to the boundary.

For fixed $n$ the positive even $C^1$ density $f_n$ and its gradient
are $O_n((1+\norm z)^{-2d})$. Its quantile is $C^2$ off zero.
In coordinates about any unit direction, differentiate the moving
halfspace integral as in \eqref{eq:formula} with $y,t\in\R^{d-1}$,
replacing $ty$ by $t^\top y$. A majorant for the needed derivatives
is $C_n(1+\norm y)^2(1+\norm y)^{-2d}$, integrable in $d-1$
dimensions. The threshold derivative is strictly negative, and
homogeneity supplies the radial variable.

\emph{Uniform control of two-dimensional sections.}
For an ordered orthonormal pair $U=(u,v)$ let $\pi_U x=(u^\top x,v^\top x)$
and denote the densities of the projected laws by $g_U,g_{n,U}$.
Use fiber integrals as representatives. Thus for a completion
$[U\ Q]$ to an orthogonal matrix,
$g_U(z)=\int_{\R^{d-2}}f(Uz+Qy)\dd y$, and similarly for $f_n$.
For the approximants, integrating the fixed-$n$ bound in $d-2$
variables gives order $O_n((1+\norm z)^{-d-2})$ for the projected
density and its gradient, so \eqref{eq:decay} applies. Their inverse
square roots are convex by projection and Borell's characterization,
since continuous representatives agreeing almost everywhere agree
throughout the interior. For the limit we need two facts.

\emph{(i) Continuity in the frame and base point.}
As $(U_n,z_n)\to(U,z)$ with $z\in\pi_U\Omega$,
$g_{n,U_n}(z_n)\to g_U(z)$. The same continuity holds for $g_U$ as
both arguments vary. In fiber coordinates use orthonormal completions
converging to a fixed completion at $U$. The majorant in
\eqref{eq:potentialbound} is integrable on $\R^{d-2}$.
Indeed, write the fiber points as $U_n z_n+Q_n y$, using frames
as column matrices and $Q_n$ for the completion. Their norms are at
least $\norm y$. The limiting fiber meets $\Omega$. Every point of
its intersection with $\overline\Omega$ is approached within the fiber
along a segment to an interior point. A supporting hyperplane at any
boundary point cuts the fiber properly, so that point is on the
relative boundary of the section. This relative boundary has zero
$(d-2)$-measure. Dominated convergence now applies, also when only
the frame and base point vary for the limit law. Thus $g_U$ is
the continuous positive representative on $\pi_U\Omega$.
For $d=2$ use interior convergence directly.

\emph{(ii) A strict gap away from the projected maximum set.}
If $z\in\pi_U\Omega$ and $z\notin\pi_U M$, then $g_U(z)<g_U(0)$.
For $d>2$ consider each upper level set $D=\{f\ge t\}$, $0<t<f(0)$,
and write $D_z$ for its fiber section in common orthogonal coordinates.
Then $(D_z+D_{-z})/2\subset D_0$ and $D_{-z}=-D_z$. Brunn--Minkowski
gives $|D_0|\ge|D_z|$, also true for empty sections. For all $t$
sufficiently close to $f(0)$, $D_z$ is empty by nested compactness
and the exclusion of $z$ from $\pi_U M$, whereas $D_0$ contains a
relative ball by interior continuity. Integration in $t$ proves the
strict gap. For $d=2$ it is immediate. We will use strictness only
at limits of projected contacts.

\emph{A uniform positive remainder.}
Let $H_n=H_{\alpha,n}$ denote the approximating directional quantiles.
They converge to $H_\alpha$ uniformly on the unit sphere and the chosen
level interval. Indeed along any convergent sequence of directions and
levels, total variation, hyperplane nullity and strict quantile crossing
give convergence to the corresponding limit. The same argument proves
joint continuity in the limit law. By Theorem~\ref{thm:norm} and differentiability,
$x_n=\nabla H_n(u)$ is in $K_{\alpha,n}$ and $u^\top x_n=H_n(u)$.
Thus $\norm{x_n}\le\max_{\norm w=1}H_n(w)$ is uniformly bounded.
Passing to the limit in $w^\top x_n\le H_n(w)\le H_{a_1,n}(w)$
for every unit $w$ puts every subsequential limit in $K_{a_1}$. For every $U=(u,v)$ put
\begin{equation}
 h=H_n(u),\quad m=v^\top x_n,\quad p=(h,m)=\pi_U x_n .
\end{equation}
The numbers $h$ are uniformly bounded above and away from zero for large
$n$. Choose $\rho>0$ with $K_{a_1}+2\rho\mathbb B\subset\Omega$.
Uniformly in $\alpha,u$ for all large $n$, we have
$x_n\in K_{a_1}+\rho\mathbb B$ by the same subsequence argument.
Thus the projected disk of radius $\rho$ about $p$ lies in $\pi_U\Omega$.
For any convergent subsequence of frames, levels and contacts with
indices tending to infinity, the limiting projection $p_*$ satisfies
\begin{equation}\label{eq:gap}
 (p_*)_1=H_{\alpha_*}(u_*)\ge H_{a_2}(u_*)
       \ge h_M(u_*)+\sigma .
\end{equation}
In particular $p_*\notin\pi_{U_*}M$.

Let $W=g_{n,U}^{-1/2}$ in the original two projected coordinates.
There are $N<\infty$, $\epsilon_0,\delta>0$ and $0<l\le L<\infty$
such that for \emph{all} $n\ge N$, levels in the interval, frames $U$
and signs $\epsilon=\pm1$, the following two bounds hold. First,
$l\le g_{n,U}\le L$ on the $\epsilon_0$-neighborhoods of $\pm p$.
Second, whenever $0<r,T<\epsilon_0$, putting
$P_1=p+(0,\epsilon r)$ and $P_2=-p+(0,\epsilon T)$ gives
\begin{equation}\label{eq:midgap}
 W(P_1)+W(P_2)-2W((P_1+P_2)/2)\ge\delta.
\end{equation}
The first assertion follows from (i) by compactness, taking
$\epsilon_0<\rho$. Failure of the second would give $n_j\ge j$,
frames and levels, and $0<r_j,T_j<1/j$ with left side below $1/j$.
Along a convergent subsequence it would tend by (i) to
$2(g_{U_*}(p_*)^{-1/2}-g_{U_*}(0)^{-1/2})>0$ by (ii) and
\eqref{eq:gap}. Shrinking $\epsilon_0$ and increasing $N$ gives both
bounds simultaneously. For the section mass of $g_{n,U}$ we also have
\begin{equation}
 A(h)\le C\int_{\R^{d-1}}(1+\norm y)^{-d}\dd y<\infty.
\end{equation}
The common majorant \eqref{eq:potentialbound} was used on fibers of
dimensions $d-1$ and $d-2$ only. It is not integrable on $\R^d$.

By \eqref{eq:formula} for $g_{n,U}$ the section mean equals
$\mathrm dH_n(u+tv)/\mathrm dt|_{t=0}=m$.
The inverse shear sends $(h,\epsilon r)$ to $P_1=(h,m+\epsilon r)$
and $(-h,\epsilon T)$ to $P_2=(-h,-m+\epsilon T)$.
The target ray point is $-P_2$.
For $0<r<r_0=(\epsilon_0/2)\sqrt{l/L}$, the source mass up to
$r$ is at most $Lr^2/2$, smaller than the target mass up to
$\epsilon_0$. Hence $T<\epsilon_0$ and $T\le r\sqrt{L/l}$.
The supporting-plane remainder is invariant under this shear.
Writing $Q=(P_1+P_2)/2$ and applying the tangent inequality at $P_1$
to $Q$ gives
\begin{equation}
 B_\epsilon=W(P_2)-W(P_1)-\nabla W(P_1)^\top(P_2-P_1)
 \ge W(P_2)+W(P_1)-2W(Q)\ge\delta .
\end{equation}
On this interval $F_\epsilon^{-3}\ge l^{3/2}$.
Using only the two small ray segments in \eqref{eq:square} gives
\begin{equation}\label{eq:uniform}
 2h A(h)\,v^\top\nabla^2 H_n(u)v=-2hJ'(h)
 \ge \frac{4}{3}\delta l^{3/2}r_0^3>0.
\end{equation}
The upper bounds for $h$ and $A(h)$ now give a common positive
lower bound for the tangential Hessian, independent of the
orthonormal pair and the level for all sufficiently large $n$.

\emph{Passage to the boundary.}
For all $n\ge N$, increasing $N$ once if necessary, choose one $c>0$
smaller than both the uniform tangential lower bound and the uniform
lower bound of $H_n$ on the unit sphere.
Homogeneity makes the radial vector a null vector of the Hessian,
and the Hessian of the Euclidean norm is the identity on unit tangent
spaces. Thus $H_n-c\norm{\cdot}$ is convex on lines missing zero.
Evenness and positivity on the sphere cover lines through zero.
Passing to the limit gives \eqref{eq:rolling} since a finite sublinear function is a support
function and support functions add under Minkowski addition. For any outward unit normals $u,v$ at $x,y$ respectively,
$x-cu$ and $y-cv$ belong to the support faces of $C_\alpha$ with
those normals. Adding the two support inequalities gives
\begin{equation}
 \ip{x-y}{u-v}\ge c\norm{u-v}^2 .
\end{equation}
This proves uniqueness and the Lipschitz bound. Locally the boundary
is a convex graph with unique supporting slope. In coordinates with
the last component of the normal bounded away from zero the graph
gradient is a quotient of normal components. It is Lipschitz, since
the graph is locally Lipschitz. Finally the minimizing directions
at each point of depth $\alpha$ are its active normals and every
support is active by Theorem~\ref{thm:norm}.
\end{proof}

\subsection{A condition on the density for positive curvature}

For a fixed level, the ball in \eqref{eq:rolling} supplies a lower
bound on radii of curvature as soon as $H_\alpha$ is $C^2$ off zero.
The next result verifies the required joint differentiability directly.
It does not assume a bound on integrals of the gradient over hyperplanes.

\begin{theorem}\label{thm:c2}
Suppose the law in Theorem~\ref{thm:norm} has a density
$f\in C^1(\R^d)$ and $\E\norm X^2<\infty$. Then
$(\alpha,u)\mapsto H_\alpha(u)$ is $C^2$ on
$(0,1/2)\times(\R^d\setminus\{0\})$. At each such level with
$M\subset\operatorname{int} K_\alpha$, the boundary of $K_\alpha$
is $C^2$ and all principal curvatures are positive. In particular
this holds at every $0<\alpha<1/2$ if the maximum is unique.
The second moment assumption may also be replaced by
$f(z)=O((1+\norm z)^{-d-1-\varepsilon})$ for some $\varepsilon>0$.
\end{theorem}

\begin{proof}
Rotate coordinates so that the quantile plane in question is $x=h$,
with remaining coordinates $y\in\R^{d-1}$. It meets $\Omega$.
Translate tangentially so that $(h,0)$ is an interior point.
This adds a linear term to the quantiles and preserves finiteness of
the second moment or the stated decay. We need no symmetry in this local calculation.
For $b$ near $h$ and $t$ near zero put
\begin{equation}\label{eq:chart}
 z=(b-t^\top y,y),\qquad g(y)=f(z),\qquad W(y)=1+\norm y^2.
\end{equation}
Choose $\delta,m>0$ so that $f(b+s,0)\ge m$ for $|s|\le\delta$,
uniformly in a closed neighborhood of $h$. Write $F=\sup f<\infty$.

First suppose the second moment is finite. Quasi-concavity gives
$f(b-t^\top y/2+s/2,y/2)\ge (m/F)g(y)$ by taking midpoints.
Integrate in $(s,y)$ over $|s|\le\delta$ and $\norm y>R$.
The absolute Jacobian of the midpoint map is $2^{-d}$. Thus
\begin{equation}\label{eq:slicetail}
 \int_{\norm y>R}W(y)g(y)\dd y
 \le C\int_{\norm Y>R/2}(1+\norm Y^2)f(x,Y)\dd x\dd Y
 \longrightarrow0
\end{equation}
uniformly in the chart. Under the alternative decay assumption, the
left side tends to zero directly, since its radial integrand in
dimension $d-1$ is $O(r^{-1-\varepsilon})$.

Next, wherever $g>0$, compare the tangent plane of $V=f^{-1/d}$
at $z$ with its values at $(b\pm\delta,0)$. With
$\widetilde V(y)=V(b-t^\top y,y)$ this gives
\begin{equation}
 \delta |V_x(z)|\le m^{-1/d}-V(z)+y^\top\nabla\widetilde V(y).
\end{equation}
Multiplication by $dV(z)^{-d-1}$ yields
\begin{equation}\label{eq:tilt}
 \delta |f_x(z)|\le d(F/m)^{1/d}g(y)-y^\top\nabla g(y).
\end{equation}
The gradient on the right is the total derivative along the tilted
plane. At a zero of $f$, all first derivatives vanish by global
nonnegativity and differentiability, so \eqref{eq:tilt} still holds.

Let $\chi$ be smooth, nondecreasing, zero up to $1$ and one from $2$
onwards. With $\chi_R(y)=\chi(\norm y/R)$, multiply \eqref{eq:tilt}
by $\psi=W\chi_R(1-\chi_S)$, $S>2R$, and integrate. Integration by
parts replaces $-\psi\,y^\top\nabla g$ under the integral by
$g((d-1)\psi+y^\top\nabla\psi)$. The derivative of the outer cutoff
contributes a nonpositive term, $y^\top\nabla W\le 2W$ and
$y^\top\nabla\chi_R$ is uniformly bounded. Letting $S\uparrow\infty$
by monotone convergence on the left gives
\begin{equation}\label{eq:dertail}
 \int_{\norm y>2R}W(y)|f_x(b-t^\top y,y)|\dd y
 \le C'\int_{\norm y>R}W(y)g(y)\dd y .
\end{equation}

Finally, truncate
$D(t,b)=\int\int_{b-t^\top y}^\infty f(x,y)\dd x\dd y$
to $\norm y\le R$. Subtract its value at $(0,h)$ to differentiate
only integrals over finite strips. In the variables $(t,b)$ the first
and second derivatives have integrands $a g$ and $-aa^\top f_x(z)$,
where $a=(y,-1)$ is a column vector. The probability tail controls
the omitted part of $D$ itself. Equations \eqref{eq:slicetail}
and \eqref{eq:dertail} give uniform convergence of both orders of
derivatives. Hence $D$ is jointly $C^2$. Since $D_b=-\int g<0$,
the implicit function theorem applied to $D(t,b)=\alpha$, followed by
homogeneity and undoing the translation, proves the first assertion.

Fix a level satisfying the inclusion. On the tangent space at any
unit $u$, $\nabla^2 H_\alpha(u)\ge cI$ by \eqref{eq:rolling}.
The $C^1$ map $u\mapsto\nabla H_\alpha(u)$ sends the unit sphere
bijectively onto the boundary. Indeed differentiability gives one
contact per direction, and Theorem~\ref{thm:rolling} gives one normal
per contact. The tangential derivative is the indicated positive
definite restriction. The inverse function theorem in local charts
makes the normal a $C^1$ function of the boundary point. The local
graph gradient, a quotient of normal components, is then $C^1$.
The derivative of the normal is the inverse of the tangential Hessian,
so its eigenvalues are positive.
\end{proof}

Here global $C^1$ includes differentiability across any support
boundary. In particular a globally $C^1$ even log-concave density
with a unique maximum satisfies the hypotheses. A bounded sublevel
set of $-\log f$ above its minimum gives at least linear growth
along rays outside a ball, hence exponential decay.

\subsection{Two obstructions to second derivatives}

At a level covered by Theorem~\ref{thm:rolling}, suppose $H_\alpha$
is $C^1$ near $e_1$ and the law is invariant under reflection in
each coordinate from the third onwards. This last condition is vacuous
in the plane. Write $H(t)=H_\alpha(e_1+te_2)$. Since
$H(t)-c\sqrt{1+t^2}$ is convex, $H'$ is strictly increasing locally.
By homogeneity and the specified reflections the contacts are
$(H(t)-tH'(t),H'(t),0,\ldots,0)$. Write the boundary locally as
$x_1=\varphi(x_2,\ldots,x_d)$ and put $g(v)=\varphi(v,0,\ldots,0)$.
The second coordinates fill an interval about $m=H'(0)$.
The normal is proportional to $(1,t,0,\ldots,0)$, whence
\begin{equation}\label{eq:graph}
 g'(H'(t))=-t,\qquad
 \frac{g'(H'(t))-g'(m)}{H'(t)-m}=-\frac{t}{H'(t)-m}.
\end{equation}
We will test the second derivative of the boundary graph itself.
A singularity in the support function alone could correspond to zero
curvature.

\begin{example}[A positive strongly log-concave density without a $C^2$ contour]
\label{ex:jump}
The regularity in Theorem~\ref{thm:rolling} cannot be raised to $C^2$ in
general. For parameters $h,\lambda>0$ use the even planar density
\begin{equation}
 f(x,y)\ \propto\
 \exp\{-x^2-y^2-(|x|-h)_+-\lambda(|x+y|-h)_+\}.
\end{equation}
Its negative log-density is strongly convex, and the maximum is unique.
Set $\alpha=P(X_1\ge h)$ and $H(t)=H_\alpha(1,t)$. The section
formula for the first derivative holds by continuity with Gaussian
domination, so $H(0)=h$ and $H'(0)=m$, the mean of the section law
of $Y$ at $X_1=h$. Write $\E_h$ for this section expectation.

The two one-sided derivatives $b_\pm$ of $H'$ at zero are finite.
Indeed $H'(t)$ is the mean in density proportional to
$f(H(t)-ty,y)$, so for $d_y=m-y$ the quotient rule gives
\begin{equation}
 b_\pm=-\frac{1}{A(h)}\int d_y^2
   f_{x,\operatorname{sign}(\pm d_y)}(h,y)\dd y ,
\end{equation}
where $f_{x,+},f_{x,-}$ denote the right and left derivatives in $x$.
The difference quotients are dominated by a polynomial times a
Gaussian, by the local boundedness of $H'$ and the piecewise formula
for $f$. For all $y$ except $0,-2h$ the jump of $f_x$ at $h$ is
$-f(h,y)$. At $y=m$ the integrand is taken as zero. Thus
\begin{equation}
 b_+-b_-=\E_h[(m-Y)|m-Y|].
\end{equation}
For some finite $h,\lambda$ this is nonzero. In fact take
$h=\lambda\to\infty$. The section density is proportional to
$\exp\{-y^2-\lambda\max(0,y,-2h-y)\}$, so it converges with all
moments to the law of $-R$, where $R$ has density
$2e^{-r^2}/\sqrt\pi$ on $r>0$. Put $a=\E R=1/\sqrt\pi$.
The limiting difference satisfies
\begin{equation}
 \E[(R-a)|R-a|]=\tfrac12-\tfrac1\pi-2\E[(a-R)_+^2]
 \ge \tfrac12-\tfrac1\pi-\frac4{3\pi^2}>0 .
\end{equation}
Choose such finite parameters. By \eqref{eq:rolling}, $b_\pm\ge c>0$.
The two limits in \eqref{eq:graph} are $-1/b_\pm$ and differ.
Thus the boundary fails to be twice differentiable.
\end{example}

\begin{example}[A critical tail with an analytic density]\label{ex:critical}
In every dimension $d\ge2$ there is a positive even real-analytic
density $f$ with $\nabla^2(f^{-1/d})\succ0$ everywhere such that
\begin{equation}\label{eq:critical}
 f(z)=O((1+\norm z)^{-d-1}),\qquad
 \E\norm X^p<\infty\quad(0<p<2),\qquad \E\norm X^2=\infty ,
\end{equation}
yet one interior depth contour fails to be twice differentiable.
The idea is to make $f_x$ small on one side of a quantile plane but
large enough on the other side to change the rate at which the section
mean moves.

\emph{A convex potential.}
Put $q=1+1/d$, $a=q/2$ and, for $s\ge0$, set
$R=e^{4d}+s^2$, $\ell=\log R$, $A(s)=R^a$, $B(s)=A(s)/\sqrt{\ell}$.
With $E(u)=\exp((1+5du^2)^2)$ define
\begin{equation}\label{eq:switch}
 F(u,s)=A(s)+E(u)+\log\big\{\exp(B(s)+s)+\exp(u^2 B(s))\big\}.
\end{equation}
The function is increasing in $s$ and has positive definite Hessian.
Indeed, for $L=A,B$ put $b=\mathrm d\log L/\mathrm d\ell$, equal to
$a$ or $a-1/(2\ell)$, respectively. Then $1/2<b\le3/4$,
$\dot b=\mathrm db/\mathrm d\ell\ge0$ and
\begin{equation}\label{eq:radial}
 L'=\frac{2sbL}{R},\qquad
 L''=\frac{L}{R}\left(2b+4(b^2-b+\dot b)\frac{s^2}{R}\right)
 \ge 2b(2b-1)\frac{L}{R}.
\end{equation}
Thus $A''\ge A/(dR)$, $B''>0$ and $|B'|\le3B/(2\sqrt R)$.
Absorb $A+E$ into both exponents in \eqref{eq:switch}.
The first, $A+E+B+s$, has positive definite Hessian. For the
second, $A+E+u^2B$, the squared mixed derivative is at most
$9u^2B^2/R$. The Schur complement is positive because
\begin{equation}\label{eq:critmatrix}
 2B+E''>9du^2B/\sqrt{\ell}.
\end{equation}
For $u^2\le\sqrt{\ell}/(5d)$ the right side is at most $9B/5$.
Otherwise $E>R\ge A$ and $E''\ge100d^2u^2E$.
The Hessian of the log of the sum of exponentials is a weighted
average of the two Hessians plus a positive semidefinite covariance
of their gradients. This proves the claim.

Write $z=(x,y)\in\R\times\R^{d-1}$ and $r=\norm y$. Set $h=1/2$,
$s_\pm=\sqrt{1+y_1^2}\pm y_1$ and
\begin{equation}\label{eq:critlaw}
 V(x,y)=(1+r^2)^a+F(h+x,s_+)+F(h-x,s_-),\qquad f=c_0V^{-d}.
\end{equation}
Both $s_\pm$ are convex. By monotonicity in $s$, each composite has
nonnegative Hessian, strictly positive in directions with nonzero
$x$ component. The first term has positive definite Hessian in $y$ by $2a>1$.
Thus $V$ is even, real analytic and strictly convex with positive
definite Hessian. The maximum of $f$ is unique and occurs at zero.

The radial term and the two $E$ terms imply
$V\ge c_1(1+\norm z)^q$. For $0<p<2$ take
$0<q\varepsilon<2-p$. In the bound
$V^{-d}\le E(h+x)^{-\varepsilon}(1+r^2)^{-a(d-\varepsilon)}$,
the first factor has all moments. The second, multiplied by $r^p$
and the radial volume element, has order $r^{p-3+q\varepsilon}$ at
infinity. This proves integrability and the finite moment assertions, and
fixes the normalizing constant $c_0$.
For bounded $x$ and large $r$, $V$ is comparable to $r^q$ uniformly
in the angle, since $s_\pm\le1+2r$. Already $|x|\le1$ therefore
gives a divergent second moment, proving \eqref{eq:critical}.

\emph{The two tilts.}
Take $\alpha=P(X_1\ge h)\in(0,1/2)$. The uniform bound
$f(x,y)\le C(1+r)^{-d-1}$ gives an integrable majorant for the
first derivatives of the moving halfspace integral in the full chart.
The threshold derivative is strictly negative, so $H_\alpha$ is
$C^1$ near $e_1$. The reflection conditions for \eqref{eq:graph} hold.
Set $\Delta=H(t)-h-ty_1$ and $N_t=\int f(h+\Delta,y)\dd y$.
Then $N_t\to N_0>0$. Subtracting the section mean at zero gives
\begin{equation}\label{eq:criticalmean}
 \begin{aligned}
 N_t(H'(t)-m)&=\int_{\R^{d-1}} J_t(y)\dd y,\\
 J_t(y)&=(y_1-m)\{f(h+\Delta,y)-f(h,y)\}.
 \end{aligned}
\end{equation}
We prove $H'(t)-m=O(t)$ for $t>0$, whereas for small $t<0$,
\begin{equation}\label{eq:rates}
 H'(t)-m\le-c_2|t|\sqrt{\log(1/|t|)} .
\end{equation}
Here and below the constants $c_i$ are positive.

Fix $0<\delta<1/4$ and $Y>2(|m|+2)$. For $|x-h|\le\delta$,
$V_x$ is bounded uniformly whenever $y_1\le Y$ or $x\le h$.
Indeed, the derivative in $u$ of the log term in \eqref{eq:switch} is
\begin{equation}
 \frac{2uB(s)}{1+\exp\{s+(1-u^2)B(s)\}} .
\end{equation}
It is bounded for $|u|\le1$, or when both $s$ and $u$ are bounded.
The reflected argument always satisfies $|h-x|\le\delta$, and $s_+$
is bounded above if $y_1\le Y$. Under either condition we obtain
$|f_x(x,y)|\le C(1+r)^{-q(d+1)}$.

For either sign of $t$, the part $r>\delta/(2|t|)$ in
\eqref{eq:criticalmean} is $O(|t|)$ by integration of
$C r^{d-2}r\,r^{-d-1}$. On the remaining range $|\Delta|\le\delta$
for small $|t|$. When $y_1>Y$, $\Delta$ has the sign of $-t$ and
$|t|y_1/2\le|\Delta|\le 2|t|y_1$ since $H(t)-h=mt+o(|t|)$.
Except when $t<0$ and $y_1>Y$, the derivative bound just proved yields
$|J_t(y)|\le C|t|(1+r)^{2-q(d+1)}$. After division by $|t|$ the
radial integrand at infinity is $O(r^{-2-1/d})$.
This proves the estimate for positive $t$.

On the exceptional part $J_t\le0$, since $V$ increases in $x\ge h$
by evenness and monotonicity in the absolute first argument of $F$.
Fix $1/q<\gamma<1$ and restrict further to
$|t|^{-\gamma}\le r\le\delta/(2|t|)$, $y_1\ge r/2$.
There $s_+$ is comparable to $r$ and
$B(s_+)$ to $r^q/\sqrt{\log r}$. Hence
$\Delta B(s_+)/s_+\ge c_3|t|^{1-\gamma q}/\sqrt{\log(1/|t|)}$
tends uniformly to infinity. At $x=h$ the first argument $h+x$
equals one. At $h+\Delta$ retain the second exponential in
\eqref{eq:switch} to obtain
\begin{equation}\label{eq:criticalgain}
 V(h+\Delta,y)-V(h,y)
 \ge (2\Delta+\Delta^2)B(s_+)-s_+-\log 2\ge\Delta B(s_+).
\end{equation}
Both potential values are comparable to $r^q$. By the mean value
theorem, $f(h,y)-f(h+\Delta,y)\ge c_4\Delta r^{-d-1}/\sqrt{\log r}$.
The angular cap has positive measure, also for counting measure when
$d=2$. Since $y_1-m\ge r/4$ and $\Delta\ge|t|r/4$ there, its
contribution to \eqref{eq:criticalmean} is at most
\begin{equation}\label{eq:critlog}
 -c_5|t|\int_{|t|^{-\gamma}}^{\delta/(2|t|)}
       \frac{\dd r}{r\sqrt{\log r}}
 \le -c_6|t|\sqrt{\log(1/|t|)} .
\end{equation}
Indeed the integral divided by $\sqrt{\log(1/|t|)}$ tends to
$2(1-\sqrt\gamma)>0$. This proves \eqref{eq:rates} after absorbing
the $O(|t|)$ terms.

The last quotient in \eqref{eq:graph} tends to zero for $t\uparrow0$
and stays bounded away from zero for $t\downarrow0$. Thus $g''(m)$
does not exist.
\end{example}

\section{Sharpness of the density power}

The following test concerns only the approach to the median. If the
projection on $u\ne0$ has a density continuous and positive at zero,
write $a(u)$ for its value there. Symmetry and integration over the
short interval from zero to the quantile give
\begin{equation}\label{eq:center}
 \lim_{\eta\downarrow0}\frac{H_{1/2-\eta}(u)}{\eta}
 =\frac1{a(u)}
 =\frac{\norm u}{\int_{u^\perp} f\,\mathrm d\mathcal H^{d-1}}
\end{equation}
when the section integral represents this continuous density after
division by $\norm u$. For even densities of convex measures the
rightmost function, extended by zero, is already known to be a norm
by the Busemann theorem of \citet[Theorem~3.3 in the preprint]{CFPP}.
This limit alone does not establish subadditivity at a fixed noncentral
level. Conversely, if the right side of \eqref{eq:center} strictly violates
midpoint convexity at three directions, so does $H_\alpha$ for every level
sufficiently close to $1/2$ from below. We use this observation twice.

\begin{theorem}\label{thm:sharp}
For every $d\ge2$ and every $0<\beta<d$ there exists a positive even
real-analytic probability density $f$ on $\R^d$, with
$\nabla^2(f^{-1/\beta})$ positive definite everywhere and all moments
finite, for which $H_\alpha$ is nonconvex for every $\alpha<1/2$ sufficiently
close to $1/2$. Consequently no Dupin floating body exists on that
interval. The density can be fixed before the level is chosen.
\end{theorem}
\begin{proof}
We first produce a compactly supported law in the plane. Fix $1<p<2$,
let $g(y)=(1+|y|)^{-p}$, and take independent $U,Y$ with $U$ uniform on
$[-K,K]$ and $Y$ of density proportional to $g$ on $[-2K,2K]$. Set
$X=U+Y$. For $|x|$ small the unnormalized section of $(X,Y)$ has
density $g$ on $[x-K,x+K]$. Write $m(x)$ for its mean and $J(x)$ for
its unnormalized centered second moment. At zero, $m(0)=0$ and
\begin{equation}
 m'(0)=\frac{2Kg(K)}{\int_{-K}^K g(y)\dd y}.
\end{equation}
Differentiating moving endpoints gives
\begin{equation}
\begin{aligned}
 J'(x)&=(x+K-m(x))^2g(x+K)-(x-K-m(x))^2g(x-K),\\
 J''(0)&=2Kg(K)\left[2(1-m'(0))-\frac{pK}{1+K}\right].
\end{aligned}
\end{equation}
For $K\ge1$ the denominator in $m'(0)$ is at least
$2\int_0^1(1+y)^{-2}\dd y=1$. It suffices to take
$K^{p-1}>4/(2-p)$, since $m'(0)\le2K^{1-p}$.
Then $J''(0)>0$ and $J'(h)>0$ for small $h>0$. For example,
$p=3/2,K=99$ give $m'(0)=11/200$ and $J''(0)=8019/100000$.

The classical derivative $f_x$ vanishes almost everywhere, so the integral
in \eqref{eq:formula} misses the moving edges. We verify $H'(0)=m(h)$
and $H''(0)=-J'(h)/A(h)$ directly, with $A(h)=\int_{h-K}^{h+K}g(y)\dd y$.
Write $D(s,x)=P(U+(1+s)Y\ge x)$, let $C$ be
the joint normalization constant and put
$I(s,x)=[(x-K)/(1+s),(x+K)/(1+s)]$.
Near $(0,h)$ this interval is interior to $[-2K,2K]$.
Conditioning on $Y$ gives
\begin{equation}
 D_x=-C\int_{I(s,x)}g,\qquad D_s=C\int_{I(s,x)}y g(y)\dd y .
\end{equation}
On the curve $D(s,H(s))=D(0,h)$ we have $H'(s)$ equal to the mean on
$I(s,H(s))$. At zero the derivative of either endpoint $y_\pm=h\pm K$
is $m(h)-y_\pm$. The quotient rule gives
$H''(0)=-J'(h)/\int_{h-K}^{h+K}g<0$.
Thus at $\alpha=D(0,h)\in(0,1/2)$ the convexity inequality for two
nearby directions fails strictly.

\emph{A second test at the center.}
Keep this $K$ and consider the unnormalized density at zero of
$X+sY$. For $|s|<1/2$ it equals
\begin{equation}
 A_s=2\int_0^{K/(1+s)}g(y)\dd y .
\end{equation}
The coefficient of $X$ equals one, so no arc-length factor is needed.
Here $A_0'= -2Kg(K)$ and $A_0''=4Kg(K)+2K^2g'(K)$, where primes
denote derivatives in $s$ at zero. Consequently
\begin{equation}\label{eq:centralpower}
 \left.\frac{\mathrm d^2}{\mathrm ds^2}\frac1{A_s}\right|_{s=0}
 =-\frac{J''(0)}{A_0^2}<0 .
\end{equation}
Fix a small $\tau>0$ with
$2/A_0>1/A_{-\tau}+1/A_\tau$. Thus the right side of \eqref{eq:center}
violates midpoint convexity at these three directions.

For the prescribed $d,\beta$, choose
$\gamma\in(\max\{\beta,d-1\},d)$ and use the preceding calculation
with $p=\gamma-d+2$, choosing $K$ and $\tau$ for that $p$. For $z\in\R^{d-2}$ define the extended convex potential
\begin{equation}
 V(x,y,z)=1+|y|+\norm z
 \quad\text{on } |x-y|\le K,\quad |y|\le2K,
\end{equation}
and set it to infinity outside. Integrating $V^{-\gamma}$ in $z$ gives
a positive constant times $(1+|y|)^{-p}$ on the strip intersection,
by scaling. The convention for $d=2$ omits $z$ throughout. The
strict violation is inherited by the higher-dimensional law.

For $\xi=(x,y,z)$ and integers $n\ge1$ use the potentials
\begin{equation}
\begin{aligned}
 V_n(\xi)={}&1+\sqrt{y^2+n^{-2}}+\sqrt{\norm z^2+n^{-2}}\\
 &+\left(\frac{x-y}{K}\right)^{2n}
   +\left(\frac{y}{2K}\right)^{2n}+n^{-1}\exp(\norm\xi^2/(16K^2)).
\end{aligned}
\end{equation}
Omit the $z$ term for $d=2$. Each term is convex. The exponential
term has positive definite Hessian, and the sum is positive, even
and real analytic.
The potentials converge almost everywhere to $V$. Uniformly in $n$, $V_n$ is
bounded below by a positive constant times
$1+\norm z+(x-y)^2+y^2$ (use $t^{2n}\ge t^2$ when $|t|\ge1$).
After integrating in $z$, a majorant for the marginal density
is a constant times $(1+(x-y)^2+y^2)^{-p}$, integrable since $p>1$.
Thus the normalized $f_n=V_n^{-\gamma}/Z_n$ converge in total
variation. Each has all moments by its Gaussian bound, with constants
allowed to depend on $n$. Put $a=\gamma/\beta>1$. The Hessian of
$V_n^a$ is
\begin{equation}
 a V_n^{a-1}\nabla^2 V_n+
 a(a-1)V_n^{a-2}\nabla V_n\nabla V_n^\top\succ0 .
\end{equation}
Multiplication by $Z_n^{1/\beta}$ preserves this property. In particular
all nontrivial density superlevel sets are strictly convex.

The midpoint violation at the fixed level from the moving-endpoint
calculation already passes to large $n$ by quantile convergence at
three fixed arguments. For the stronger assertion let
\begin{equation}
 B_{n,s}(t)=\int_{\R^{d-1}} V_n(t-sy,y,z)^{-\gamma}\dd y\dd z .
\end{equation}
At $s=0,\pm\tau$ these integrals are continuous in $t$ by domination
by $C(1+\norm z+y^2)^{-\gamma}$. On the fiber $t=0$ the two strip
boundaries meet a set of fiber measure zero. Thus
$B_{n,s}(0)\to c_{d,\gamma} A_s$, with the same positive constant
in all three directions. Total variation alone would not imply this
section convergence. Fix a large $n$ preserving the strict reciprocal
inequality. With $u_s=(1,s,0,\ldots,0)$, symmetry gives
\begin{equation}\label{eq:midinv}
 \eta Z_n=\int_0^{H_{1/2-\eta,n}(u_s)}B_{n,s}(t)\dd t,\qquad
 \lim_{\eta\downarrow0}\frac{H_{1/2-\eta,n}(u_s)}{\eta Z_n}
 =\frac1{B_{n,s}(0)}.
\end{equation}
The strict violation holds for all sufficiently small positive $\eta$.
No derivative has been passed through the approximation.
\end{proof}

\begin{example}[A finite certificate for the analytic approximation]\label{ex:finitepower}
Take $d=2$, $\gamma=3/2$, $K=99$, $n=10^7$ and $s=0,\pm1/3$.
This example works for $0<\beta\le3/2$ since the Hessian argument
allows $a=1$. For $|t|\le10^{-4}$ put
$I=[(t-K)/(1+s),(t+K)/(1+s)]$ and $Y=K/(1+s)\le148.5$.
On $I$, $|y|<149$, $|t-sy|<50$, and the smoothing and exponential
terms together increase $1+|y|$ by at most $4/n$ before adding the
two powers. The first power integrates to $2Y/(2n+1)$ on $I$.
The second integrates to at most $4K/(2n+1)$ there, or more sharply
to $2Y(149/198)^{2n}$. Using the first of these upper bounds and the
$3/2$ Lipschitz constant of $v^{-3/2}$ on $v\ge1$, we obtain
\begin{equation}
 \left|B_{n,s}(t)-\int_I g\right|
 \le\frac32\left(\frac{8Y}{n}+\frac{2Y+4K}{2n+1}\right)
       +\frac{2Y}{3n-1}<\frac{2500}{n}.
\end{equation}
The last term bounds the integral off $I$ using only the first power.
Shifting $I$ back costs at most $3|t|$. Since
$A_s=4(1-\sqrt{(1+s)/(100+s)})$, squaring rational bounds gives
\begin{equation}
 B_{n,0}(t)<3.601,\quad B_{n,-1/3}(t)>3.672,\quad
 B_{n,1/3}(t)>3.538,\qquad B_{n,s}(t)>3 .
\end{equation}
With $u=(x-y)/K$ and $v=y/(2K)$,
$V_n^2\ge(1+u^{2n})(1+v^{2n})$ gives
$Z_n\le2K^2(2+2/(3n/2-1))^2<2\cdot10^5$.
For $0<\eta\le10^{-9}$ the three quantiles lie below $10^{-4}$
by \eqref{eq:midinv}. The midpoint excess divided by $\eta Z_n$
is at least
\begin{equation}
 \frac1{3.601}-\frac1{2(3.672)}-\frac1{2(3.538)}>\frac1{5000}.
\end{equation}
All displayed decimals in these inequalities denote rationals.
\end{example}

For an even density and $\beta\ge d$, convexity of the extended power
$f^{-1/\beta}$ implies convexity of
$f^{-1/d}$ by taking a power at least one. Hence Theorems~\ref{thm:norm} and~\ref{thm:sharp}
identify the exact universal threshold. The parameter $\beta$ here describes
the \emph{density}. No value $\beta<d$ corresponds to an $s$-concavity
assumption on the measure in Borell's hierarchy by this power formula.

\section{A counterexample with elliptical superlevel sets}
The power threshold leaves open how much can be inferred from the
shapes of the levels of $f$. Even ellipses can have markedly different
eccentricities and long axes at different heights. Their central
chords then combine in a way that can violate the
triangle inequality for the limit in \eqref{eq:center}.

\begin{proposition}\label{prop:ellipses}
There is a positive even real-analytic planar density with every proper
nonempty superlevel set below the maximum an origin-centered ellipse
(including its interior), such that for \emph{all} $\alpha<1/2$ sufficiently
close to $1/2$ no Dupin floating body exists. Each of these Tukey regions
has a point with multiple minimizing directions. The explicit choice
$n=100$ below works throughout $0<1/2-\alpha\le1/3000$.
\end{proposition}

\begin{proof}
For $r>0$ put
\begin{equation}
 C(r)=\operatorname{diag}\left(16r,\frac{r(1+r)}{2}\right),\qquad
 E_r=\{x:x^\top C(r)^{-1}x\le1\}.
\end{equation}
These ellipses are strictly nested. Their level coordinate $v(x)$ is the
unique nonnegative solution of
\begin{equation}
 v=\frac{x_1^2}{16}+\frac{2x_2^2}{1+v}.
\end{equation}
The derivative of the left side minus the right side with respect to
$v$ is at least one. Thus $v$ is real analytic, including at zero.
Write $L=\sqrt{16\cdot511}$, so
$C(1)=\operatorname{diag}(16,1)$ and
$C(511)=L^2\operatorname{diag}(1,16)$. Put
\begin{equation}
 w_n(r)=\sqrt{n/\pi}\left(e^{-n(r-1)^2}+L^{-1}e^{-n(r-511)^2}\right),
 \quad f_n(x)=Z_n^{-1}\int_{v(x)}^\infty w_n(r)\dd r ,
\end{equation}
where $Z_n=\pi\int_0^\infty w_n(r)\sqrt{\det C(r)}\dd r$.
This gives the asserted regularity and superlevel sets since $w_n>0$.
The layers have only polynomial growth of area and diameter, ensuring
finite moments of every order.

For each fixed nonzero $u$, let $a_n(u)$ be the density at zero of
$\ip{u}{X}$ under $f_n$. Change variables from $E_r$ to the unit disk.
For $\sigma_r^2=u^\top C(r)u$ the projection of area measure on
$E_r$ has density at $t$ equal to
\begin{equation}\label{eq:chord}
 k_u(r)\sqrt{(1-t^2/\sigma_r^2)_+},\qquad
 k_u(r)=\frac{2\sqrt{\det C(r)}}{\sigma_r}.
\end{equation}
Indeed, the change of variables contributes the area determinant,
the disk chord has length $2\sqrt{(1-t^2/\sigma_r^2)_+}$,
and the longitudinal variable contributes $1/\sigma_r$.
This last factor is essential for $u=e_1+e_2$.
At $r=511$ a common scaling of both semiaxes by $L$ multiplies the
central chord density by $L$, canceled by the weight $L^{-1}$. Hence
\begin{equation}
 Z_n a_n(u)=2\int_0^\infty
 \frac{\sqrt{\det C(r)}}{\sqrt{u^\top C(r)u}}w_n(r)\dd r
 \longrightarrow
 8\left(\frac{1}{\sqrt{16u_1^2+u_2^2}}+
         \frac{1}{\sqrt{u_1^2+16u_2^2}}\right).
\end{equation}
The integrand factor extends continuously to zero and grows at most
polynomially. The same central-chord bound dominates nearby parallel
sections, so the projection density is continuous at zero. Its strict
positivity and symmetry imply for fixed $n,u$
\begin{equation}
 H_{1/2-\eta,n}(u)/\eta\longrightarrow 1/a_n(u)
 \qquad (\eta\downarrow0).
\end{equation}
On taking reciprocals of the preceding chord limit and dropping a common
positive factor, the values at $e_1,e_2,e_1+e_2$ are
$4/5,4/5,\sqrt{17}/2$. The third exceeds the sum of the first two.
Fix $n$ sufficiently large to retain this strict inequality, then take
$\eta>0$ sufficiently small. This violates subadditivity.

\emph{Explicit width and levels.}
We certify the same conclusion with $n=100$.
Let $C_u=k_u(1)+L^{-1}k_u(511)$, so that
$C_{e_1}=C_{e_2}=10$ and $C_{e_1+e_2}=16/\sqrt{17}$.
Extend $k_u$ by zero on the negative axis. For $s\in\{1,511\}$,
\begin{equation}
 \left|\frac{k_u(r)}{k_u(s)}-1\right|\le |r-s|/s,\qquad r\in\R.
\end{equation}
For $r>0$ both semiaxis ratios lie between $1$ and $r/s$
in either order, and $k_u$ is increasing in the semiaxes and
homogeneous of degree one in them. Each full Gaussian kernel is
the law of $R_s\sim N(s,1/200)$. Thus
$\E|R_s-s|/s\le1/\sqrt{100\pi}<0.06$. The unnormalized
projection density $b_u(t)$ in \eqref{eq:chord}, integrated against
$w_{100}$, satisfies $b_u(t)\le1.06 C_u$ globally.
For $R_s<1/2$ the ratio $k_u(R_s)/k_u(s)$ is at most one.
This part loses at most $0.02$ in expectation by Chebyshev's
inequality. For $r\ge1/2$ and the three directions,
$\sigma_r^2\ge3/8$. On $|t|\le1/10$ the chord factor is at least
$1-2/75$. Consequently
\begin{equation}
 b_u(t)\ge (1-2/75)(1-0.06-0.02)C_u>0.89 C_u .
\end{equation}
The area determinant factor at $r$ is at most
$(1+(r/s)^2)\sqrt{\det C(s)}$ for $r\ge0$, so
$Z_{100}\le4\pi(1+L)(2+1/200)<2400$.
For $0<\eta\le1/3000$ the two axial quantiles are below $1/10$,
since $\eta Z_{100}<0.8$ and each axial integral to $1/10$
exceeds $0.89$. Writing $H=H_{1/2-\eta,100}$, we get
\begin{equation}
 \frac{H(e_1+e_2)}{\eta Z_{100}}\ge\frac{\sqrt{17}}{16(1.06)}
 >\frac{2}{10(0.89)}
 \ge\frac{H(e_1)+H(e_2)}{\eta Z_{100}}.
\end{equation}
Only the global upper density bound is needed on the diagonal.

Finally, since $H_\alpha$ is not sublinear, some support value of $K_\alpha$ must be strictly below its
quantile bound. At a contact point of that support, at least one quantile
inequality is active by compactness. If there were only one active
unit normal $u_0$, every vector $v$ with $\ip{u_0}{v}<0$ would give
a feasible short move, by continuity near $u_0$ and uniform slack
elsewhere. This would force the chosen supporting normal to be $u_0$,
a contradiction. Thus at least two active normals minimize the
halfspace mass at the contact point, whose depth is $\alpha$.
\end{proof}

This failure of the Dupin property goes beyond nonsmoothness alone.
A $C^1$ central boundary suffices for the property under hyperplane
nullity \citep[Proposition~31 in the preprint]{NSW}, while Example~\ref{ex:plateau}
shows that the converse fails. The smoothed square construction in
\citet[Section~5.1 in the author manuscript]{GN} retains a plateau
and straight sides, and their rounded triangle in Section~5.2 of
that manuscript drops central symmetry. Here the
density is positive on the whole plane and strictly quasi-concave,
and all the stated levels fail for a single symmetric law.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex were used extensively in the mathematical
development and writing of this paper. Their work included proposing
and deriving the section decomposition, developing and revising the
approximation and regularity arguments, constructing counterexamples,
and testing proof steps for gaps and limiting cases. They searched
the literature, compared versions of cited results and translated
between quantile conventions. They also wrote and ran code for
numerical experiments and exact arithmetic checks, drafted and edited
the English text, prepared the \LaTeX{} source, and checked the
typesetting and internal references. The proofs in the paper are
analytical and do not depend on numerical experiments.


\begin{thebibliography}{11}

\bibitem[Bobkov(2010)]{B}
Bobkov, S. G. (2010). Convex bodies and norms associated to convex measures.
\href{https://doi.org/10.1007/s00440-009-0209-7}{\textit{Probab. Theory Related Fields} \textbf{147} 303--332}.

\bibitem[Borell(1974)]{Bo}
Borell, C. (1974). Convex measures on locally convex spaces.
\textit{Ark. Mat.} \textbf{12} 239--252.

\bibitem[Brunel(2019)]{Br}
Brunel, V.-E. (2019). Concentration of the empirical level sets of
Tukey's halfspace depth. \textit{Probab. Theory Related Fields}
\href{https://doi.org/10.1007/s00440-018-0850-0}{\textbf{173} 1165--1196}.
Preprint \href{https://arxiv.org/abs/1605.09456v3}{arXiv:1605.09456v3}.

\bibitem[Cordero-Erausquin et~al.(2015)]{CFPP}
Cordero-Erausquin, D., Fradelizi, M., Paouris, G. and Pivovarov, P. (2015).
Volume of the polar of random sets and shadow systems.
\textit{Math. Ann.} \textbf{362} 1305--1325.
Preprint \href{https://arxiv.org/abs/1311.3690v1}{arXiv:1311.3690v1}.

\bibitem[Gach and Hochgerner(2026)]{GH}
Gach, F. and Hochgerner, S. (2026). On the asymptotic shape of quantile
surfaces. Preprint \href{https://arxiv.org/abs/2609.31345v3}{arXiv:2609.31345v3}.

\bibitem[Gijbels and Nagy(2016)]{GN}
Gijbels, I. and Nagy, S. (2016). On smoothness of Tukey depth contours.
\textit{Statistics} \textbf{50} 1075--1085.
\href{https://lirias.kuleuven.be/retrieve/3523e646-621e-441a-8a9a-24a15febb7a9}{Author manuscript}.

\bibitem[Gouri\'eroux, Laurent and Scaillet(2000)]{GLS}
Gouri\'eroux, C., Laurent, J.-P. and Scaillet, O. (2000).
Sensitivity analysis of values at risk.
\textit{J. Empir. Finance} \textbf{7} 225--245.

\bibitem[Kong and Mizera(2012)]{KM}
Kong, L. and Mizera, I. (2012). Quantile tomography: Using quantiles with
multivariate data. \textit{Statist. Sinica} \textbf{22} 1589--1610.

\bibitem[Molchanov and Turin(2021)]{MT}
Molchanov, I. and Turin, R. (2021). Convex bodies generated by sublinear
expectations of random vectors. \textit{Adv. in Appl. Math.} \textbf{131}
102251. Preprint \href{https://arxiv.org/abs/2006.02186v2}{arXiv:2006.02186v2}.

\bibitem[Nagy(2025)]{N}
Nagy, S. (2025). Halfspace depth.
\textit{WIREs Comput. Stat.} \textbf{17} e70038.

\bibitem[Nagy, Sch\"utt and Werner(2019)]{NSW}
Nagy, S., Sch\"utt, C. and Werner, E. M. (2019).
Halfspace depth and floating body.
\textit{Statist. Surv.} \textbf{13} 52--118.
\href{https://par.nsf.gov/servlets/purl/10318071}{Page proofs dated 18 June 2019}.
Preprint \textit{Data depth and floating body},
\href{https://arxiv.org/abs/1809.10925v1}{arXiv:1809.10925v1}.

\end{thebibliography}
\end{document}